\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{needspace}
\definecolor{ink}{HTML}{184D63}
\definecolor{dualc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Exponential decay and mass of the critical planar three-state Potts model in a magnetic field},pdfauthor={Yan Ru Pei},pdfkeywords={Potts model, magnetic field, random-cluster model, exponential decay, correlation length, mass gap, near-critical scaling limit}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf 1}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cG}{\mathcal G}
\newcommand{\cA}{\mathcal A}
\newcommand{\sE}{\mathsf E}
\newcommand{\fg}{\mathfrak g}
\newcommand{\Lam}{\Lambda}
\newcommand{\om}{\omega}
\newcommand{\eps}{\varepsilon}
\newcommand{\bC}{\mathbf C}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\re}{Re}
\newcommand{\cl}{\overline}
\newcommand{\con}{\leftrightarrow}
\newcommand{\law}{\overset{d}{=}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\BackboneProp}{Proposition~C.11}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\tikzset{every picture/.append style={line width=0.6pt}}
\title{\bfseries Exponential decay and mass of the critical planar\\ three-state Potts model in a magnetic field}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 23, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25583069}}
\begin{document}
\maketitle
\begin{abstract}
At its critical temperature the three-state Potts model on the square lattice has correlations that decay like a power of the distance. We show that a magnetic field \(H>0\) which favours one of the three colours makes them decay exponentially, and that the correlation length is \(H^{-15/28+o(1)}\) as \(H\to0\). More precisely, the correlation length is of the order of the length \(L\) at which \(HL^2\pi(L)=1\), where \(\pi\) is the one-arm probability of the critical random-cluster model. For the Ising model this is a theorem of Camia, Jiang and Newman. Our proof covers both models. It works on the lattice with crossing estimates, and it uses neither scaling limits nor the correlation inequalities that are special to the Ising model. Only the value of the exponent rests on more, namely on the one-arm exponent \(2/15\), which is known from recent preprints. The proof uses the fact that, with high probability, a bounded number of large clusters surrounds a box in such a way that consecutive ones are joined by a lattice edge. For rectangles this is a theorem of Duminil-Copin, Manolescu and Tassion, for which we give another proof. For the three-state model we then show that the magnetization field has a scaling limit in a field of strength \(h\), and that its mass is exactly \(\mathbf Ch^{15/28}\) with \(0<\mathbf C<\infty\). We also find the limit of the magnetization, divided by the one-arm probability at the natural scale. This second part uses a theorem on the loops of the random-cluster model from a recent preprint of OpenAI. It is not yet refereed, and a public audit disputes its proof.
\end{abstract}

\section{Introduction}

\subsection{The model and the results}

In the \(q\)-state Potts model every vertex \(x\) of \(\Z^2\) carries a colour \(\sigma_x\in\{1,\dots,q\}\), and neighbours prefer to agree. We take the critical inverse temperature \(\beta_c=\log(1+\sqrt q)\) and add a field \(H\ge0\) which favours the first colour. The weight of a configuration is
\begin{equation}\label{eq:weight}
 \exp\Bigl(\beta_c\sum_{x\sim y}\1\{\sigma_x=\sigma_y\}+H\sum_x\1\{\sigma_x=1\}\Bigr).
\end{equation}
For \(q=2\) this is the Ising model in the field \(H/2\). At \(H=0\) and \(q\in\{2,3\}\) the transition is continuous \cite{DST}, and the correlations decay like a power of the distance. For the Ising model Camia, Jiang and Newman \cite{CJN1} proved that a field makes them decay exponentially and that the mass, the inverse of the correlation length, is of order \(H^{8/15}\). We extend this to \(q=3\).

The natural length comes from the random-cluster representation. Let \(\phi\) be the critical random-cluster measure on \(\Z^2\) with cluster weight \(q\). Put \(|x|=\max(|x_1|,|x_2|)\) and \(\Lam_r=\{x\in\Z^2:|x|\le r\}\), and let \(\pi(r)=\phi[0\con\partial\Lam_r]\) be the probability that the cluster of the origin reaches distance \(r\). For \(0<H\le1\) let
\begin{equation}\label{eq:L}
 L(H)=\min\{r\ge1:\ Hr^2\pi(r)\ge1\}.
\end{equation}
A typical large cluster in a box of side \(r\) has about \(r^2\pi(r)\) vertices. So \(L(H)\) is the scale at which one large cluster begins to feel the field.

\Needspace{12\baselineskip}
\begin{theorem}\label{th:lattice}
Let \(q\in\{2,3\}\), \(0<H\le1\) and \(L=L(H)\). The constants \(c,C\in(0,\infty)\) depend on \(q\) only.
\begin{enumerate}
\item[(i)] The Potts measures in \(\Lam_n\) with free boundary conditions and with boundary colour \(1\) converge to the same measure \(\mu_H\) as \(n\to\infty\).
\item[(ii)] Let \(m,d\ge0\) be integers. If the event \(E\) is determined by the colours in \(\Lam_m\) and \(F\) by the colours outside \(\Lam_{m+d}\), then
\[
 |\mu_H(E\cap F)-\mu_H(E)\mu_H(F)|\le C\Bigl(1+\frac mL\Bigr)e^{-cd/L}.
\]
\item[(iii)] Let \(m(H)\) be the supremum of all \(m\ge0\) for which there is a constant \(C_m\) with
\[
 |\Cov_{\mu_H}(\1\{\sigma_x=i\},\1\{\sigma_y=j\})|\le C_me^{-m|x-y|}\qquad\text{for all }x,y\in\Z^2\text{ and all colours }i,j.
\]
Then \(c/L(H)\le m(H)\le C/L(H)\). If \(q=3\), the correlation length \(1/m(H)\) is \(H^{-15/28+o(1)}\) as \(H\downarrow0\).
\end{enumerate}
\end{theorem}

For \(q=2\) one has \(\pi(r)\asymp r^{-1/8}\), so \(L(H)\asymp H^{-8/15}\), and (iii) is the theorem of \cite{CJN1}. For \(q=3\) the exponent follows from \(\pi(r)=r^{-2/15+o(1)}\).

The second theorem concerns \(q=3\) and the scaling limit. As the results we build on are stated with Euclidean discs, let \(\varpi(N)\) be the \(\phi\)-probability that the cluster of the origin contains a vertex at Euclidean distance at least \(N\). It is of the same order as \(\pi(N)\). Put
\[
 a_N=\frac1{N^2\varpi(N)},\qquad \Phi_N^{(j)}=a_N\sum_{x\in\Z^2}\bigl(\1\{\sigma_x=j\}-\tfrac13\bigr)\delta_{x/N}\qquad(j=1,2,3),
\]
where \(\delta_z\) is the unit mass at \(z\in\R^2\). For \(h>0\) we give the colours the law \(\mu_{H_N}\) with \(H_N=ha_N\), so that \(L(H_N)\) is of order \(N\). For \(g\in C_c^\infty(\R^2)\), a unit vector \(e\) and \(u\ge0\) let \((T_ug)(z)=g(z-ue)\).

\Needspace{14\baselineskip}
\begin{theorem}\label{th:field}
Let \(q=3\) and \(h>0\).
\begin{enumerate}
\item[(a)] As \(N\to\infty\) the fields \((\Phi_N^{(1)},\Phi_N^{(2)},\Phi_N^{(3)})\) converge jointly in law, in the local Sobolev space \(H^{-s}_{\rm loc}(\R^2)\) for every \(s>1\), to fields \((\Phi^{h,(1)},\Phi^{h,(2)},\Phi^{h,(3)})\) whose joint law is invariant under translations and rotations.
\item[(b)] The covariances of these fields decay exponentially. For a unit vector \(e\) let \(m(h)\) be the supremum of all \(m\ge0\) such that for all \(f,g\in C_c^\infty(\R^2)\) and all colours \(i,j\) there is a constant \(C\) with
\[
 |\Cov(\Phi^{h,(i)}(f),\Phi^{h,(j)}(T_ug))|\le Ce^{-mu}\qquad(u\ge0).
\]
There is a constant \(\bC\in(0,\infty)\), which depends neither on \(h\) nor on \(e\), such that
\[
 m(h)=\bC\,h^{15/28}.
\]
\item[(c)] Let \(N(H)=\min\{N\ge1:HN^2\varpi(N)\ge1\}\). There is \(B\in(0,\infty)\) such that
\[
 \frac{\mu_H(\sigma_0=1)-\frac13}{\varpi(N(H))}\longrightarrow B\qquad(H\downarrow0).
\]
\end{enumerate}
\end{theorem}

There is also a mixing bound for all bounded functions of the field, see \eqref{eq:fieldmix}. The magnetization \(\mu_H(\sigma_0=1)-\frac13\) is \(H^{1/14+o(1)}\). This exponent was known in effect: Duminil-Copin and Manolescu \cite[Theorem~1.10]{DM} show that the magnetization is of order \(\pi(L(H))\). Part~(c) replaces the exponent by a limit.

\subsection{What the theorems rest on}\label{sec:status}

\emph{Theorem~\ref{th:lattice} without the exponent.} The proof uses published results on the critical random-cluster model \cite{DST,DM,DMT} and one bound from our preprint \cite{PeiBackbone}, for four strands of interfaces in an annulus (Proposition~\ref{pr:strands} below). That bound rests in turn on the half-plane bound (6.7) of \cite{DMT}, whose proof there is a reference to the case \(q=2\) in \cite{CDH}. No scaling limit is used.

\emph{The exponent \(15/28\).} It uses \(\pi(r)=r^{-2/15+o(1)}\) for \(q=3\), which we take from \cite[Theorem~1.4]{PeiNesting}. This is a preprint. Its proof goes through the height function of the six-vertex model and uses further preprints that have not been refereed: one of Duminil-Copin, Kozlowski, Lammers and Manolescu \cite{DKLM} and one of OpenAI \cite{OAIgff}, with the repairs described in \cite{PeiNesting}, and three earlier ones of ours, listed in \cite[Section~1.3]{PeiNesting}. It does not use the preprint \cite{OAI} discussed next. The exponent appeared first in another preprint of OpenAI \cite[Lemma~5.4]{OAIocc}, whose proof does use \cite{OAI}.

\emph{Theorem~\ref{th:field}.} It starts from the scaling limit of the magnetization field at \(h=0\), \cite[Theorem~1.2]{PeiField}, which is also a preprint. Besides results on conformal loop ensembles, one of them from a preprint of Miller and Yuan \cite{MY}, that paper uses the following theorem: for \(1\le q<4\) the loops of the critical model in the whole plane converge to the nested whole-plane conformal loop ensemble. This is Theorem~1.1(ii) of the preprint \cite{OAI}. In \cite{PeiField} it is quoted from a later preprint of OpenAI, \cite[Theorem~1.1(ii)]{OAIlater}. The proof there uses the same estimate (9.7) which is discussed below, so it gives no independent support. Neither preprint has been refereed. We take the theorem as given. An AI-assisted check of its proof in \cite{OAI}, which took the published results used there for granted, found several points that need repairs, none of which in our view affects the theorem. The main ones are the proof of Lemma~14.1 there, where the printed references form a circle which an estimate in the same proof removes, and some steps in Section~9 which are not written out.

A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OAI} is not established by the proof as written. It rates this finding critical, and reports that three further AI checks tried to refute it and did not. The objection concerns the power saving in (9.7) of \cite{OAI} (Section~9.3 there, Section~7.3 in the numbering of the audit), which is used to estimate mixed second differences of a certain function. According to the audit, its derivation never uses the differences. The same argument would then also bound the function itself, which contradicts other statements of \cite{OAI}, so that some step would have to be false. We considered this objection, again with AI assistance, and do not agree with it. The function contains two insertions. Each of them is a sum over the position of a marked step on a lattice path which starts at a boundary point \(p\). After taking differences only finitely many positions remain, all far from \(p\), and the path from \(p\) to them carries a plain string. So an insertion then costs only a constant. For the function itself the number of positions is of the order of the inverse mesh size. In the copies which are reflected an odd number of times the text gives no bound for this sum, because there the rule for deforming the path holds only in the other winding expansion. So the argument, as written, does not give a power saving for the function itself. The point is disputed, and all of Theorem~\ref{th:field} depends on it. Theorem~\ref{th:lattice} does not. Our check does not replace peer review.

\subsection{Earlier work}\label{sec:earlier}

\emph{The Ising model.} The critical and near-critical magnetization fields were constructed by Camia, Garban and Newman \cite{CGN1,CGN2}. Exponential decay in a field, the order \(H^{8/15}\) of the mass on the lattice and the form \(Ch^{8/15}\) in the limit are due to Camia, Jiang and Newman \cite{CJN1}. In \cite{CJN2} they gave a second proof of one of the two bounds and showed that the magnetization divided by \(H^{1/15}\) converges. Klausen and Raoufi \cite{KR} found a proof by random currents, and Jiang and Klausen \cite{JK} a shorter one. Zamolodchikov \cite{Zam} predicted the full spectrum of the limit, with eight masses, and Jiang and Klausen \cite{JKgap} proved recently that the lowest mass is isolated. Random currents, the GHS inequality and the exact asymptotics of the critical two-point function are not available for \(q=3\).

\emph{The random-cluster model.} Duminil-Copin and Manolescu \cite{DM} proved scaling relations for \(1<q\le4\), among them the one for the magnetization in a field quoted above, and Chen et al.\ \cite{CDHJKMX} found the value \(1/15\) of that exponent for \(q=4\). Neither paper treats the decay of correlations in a field. Duminil-Copin, Manolescu and Tassion \cite[Theorem~7.5]{DMT} proved for \(1\le q<4\) that with high probability a rectangle is crossed by a chain of boundedly many large clusters, consecutive ones joined by a closed edge. The fine asymptotics of the two-point function near the critical point at \(H=0\) are due to D'Alimonte and Manolescu \cite{DaM}.

\emph{Physics.} In field theory the magnetic field of the three-state model has dimension \(28/15\), and so the masses are proportional to \(h^{15/28}\). Delfino and Grinza \cite{DG} described how the particle spectrum should change with the temperature and the field, and Lepori, T\'oth and Delfino \cite{LTD} computed it numerically. We have not found a theorem on the decay of correlations for \(q=3\) at the critical temperature in a small field.

\subsection{How the proof works}

Add a vertex \(\fg\), the ghost, and join it to every vertex of the lattice. The Potts model in a field \(H\ge0\) then has a random-cluster representation in which clusters joined to \(\fg\) have colour \(1\), and the others choose their colours independently. If a circuit of vertices joined to \(\fg\) surrounds a box, the colours inside no longer feel what happens outside. So we have to show that such circuits are likely in an annulus of size a large multiple of \(L(H)\). A Peierls argument then gives exponential decay.

A circuit of vertices joined to \(\fg\) need not lie in one cluster. It is enough to have a chain of clusters, each large enough to be joined to \(\fg\), consecutive ones connected by a single lattice edge. In the Ising case \cite{CJN1} such chains are taken from the scaling limit, whose loops touch each other. On the lattice, for \(1\le q<4\), they are given by \cite[Theorem~7.5]{DMT} (Figure~\ref{fig}, left). The proof there uses a bound for six arms, \cite[Lemma~7.9]{DMT}, which is proved by reference and does not say whether neighbouring arms may have common vertices. We need the case in which they may, and give a proof based on Proposition~\ref{pr:strands}. First, a path across a rectangle with the least number of closed edges has a bounded number of them, because each further obstacle has probability at most \(1-\eta\). The path then runs through a bounded number of clusters, but some of them may be small. By the pigeonhole principle there is a scale such that the clusters on the path are either much larger or much smaller than it. If two consecutive large clusters were not joined by an edge, they would come close to each other near a point without touching. This would give four strands of interfaces in an annulus (Figure~\ref{fig}, right), or six arms, with a probability smaller than the square of the ratio of the radii. So it happens nowhere in the rectangle.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.92]
 \draw[gray] (0,0) rectangle (7,2.6);
 \fill[ink!30,draw=ink] plot[smooth cycle,tension=0.8] coordinates {(-0.25,1.0) (0.5,1.9) (1.3,1.7) (2.05,2.0) (2.35,1.35) (1.6,0.95) (0.9,1.15) (0.2,0.55)};
 \fill[ink!30,draw=ink] plot[smooth cycle,tension=0.8] coordinates {(2.62,1.45) (3.2,2.1) (3.9,1.6) (4.6,1.5) (4.75,0.95) (4.0,0.75) (3.3,1.0) (2.9,0.45) (2.55,0.7)};
 \fill[ink!30,draw=ink] plot[smooth cycle,tension=0.8] coordinates {(5.02,1.1) (5.5,1.9) (6.3,2.05) (7.25,1.7) (7.2,1.0) (6.4,1.2) (5.8,0.6) (5.2,0.55)};
 \draw[dualc,line width=1.6pt] (2.37,1.33)--(2.6,1.33);
 \draw[dualc,line width=1.6pt] (4.77,1.0)--(5.0,1.0);
 \node[ink] at (1.15,1.42) {\small\(\cC_1\)};
 \node[ink] at (3.6,1.28) {\small\(\cC_2\)};
 \node[ink] at (6.15,1.5) {\small\(\cC_3\)};
 \fill[black] (3.5,3.5) circle (1.6pt) node[above] {\small\(\fg\)};
 \draw[black,densely dotted] (3.5,3.5)--(1.0,1.75) (3.5,3.5)--(3.35,1.95) (3.5,3.5)--(6.0,1.95);
 \begin{scope}[shift={(11,1.55)}]
  \draw[gray] (-1.9,-1.9) rectangle (1.9,1.9);
  \draw[gray] (-0.42,-0.42) rectangle (0.42,0.42);
  \draw[ink,line width=5pt,opacity=0.3] plot[smooth] coordinates {(-0.25,0.05) (-0.9,-0.12) (-1.4,0.18) (-2.15,0.05)};
  \draw[ink,line width=5pt,opacity=0.3] plot[smooth] coordinates {(0.25,-0.05) (0.85,0.15) (1.45,-0.15) (2.15,0.05)};
  \draw[ink] plot[smooth] coordinates {(-0.25,0.05) (-0.9,-0.12) (-1.4,0.18) (-2.15,0.05)};
  \draw[ink] plot[smooth] coordinates {(0.25,-0.05) (0.85,0.15) (1.45,-0.15) (2.15,0.05)};
  \draw[dualc] plot[smooth] coordinates {(-0.42,-0.3) (-0.95,-0.62) (-1.3,-0.5) (-1.9,-0.85)};
  \draw[dualc] plot[smooth] coordinates {(0.42,-0.33) (0.9,-0.38) (1.35,-0.75) (1.9,-0.7)};
  \draw[dualc] plot[smooth] coordinates {(0.42,0.28) (0.85,0.6) (1.4,0.45) (1.9,0.8)};
  \draw[dualc] plot[smooth] coordinates {(-0.42,0.32) (-0.9,0.4) (-1.35,0.8) (-1.9,0.7)};
  \node[ink] at (-2.42,0.05) {\small\(\kappa\)};
  \node[ink] at (2.46,0.05) {\small\(\kappa'\)};
  \node[dualc] at (-1.25,-0.92) {\small\(c_1\)};
  \node[dualc] at (1.25,-1.08) {\small\(c_2\)};
  \node[dualc] at (1.25,0.86) {\small\(c_3\)};
  \node[dualc] at (-1.2,1.1) {\small\(c_4\)};
 \end{scope}
\end{tikzpicture}
\caption{Left: a chain of large clusters across a rectangle. Consecutive clusters are joined by a lattice edge (red), which need not be open. Each of them is joined to the ghost \(\fg\) with probability close to \(1\). Right: two large clusters come near a point and are not joined by an edge. In each of the two sectors between their arms \(\kappa,\kappa'\) there are two interfaces which run along no common edge.}
\label{fig}
\end{figure}

For the field in the scaling limit we need exponential moments uniform in the mesh. In the Ising case they come from the GHS inequality. Here we use a functional of the cluster sizes that increases when clusters merge, so that one can wire a grid and treat small boxes separately. The upper bound on the mass comes from reflection positivity. The exact form \(\bC h^{15/28}\) follows from the scaling of the field at \(h=0\).

Section~\ref{sec:prelim} collects the facts we use. Section~\ref{sec:chain} deals with the chain. Sections~\ref{sec:decay} to~\ref{sec:mass} prove Theorem~\ref{th:lattice}, and Section~\ref{sec:field} proves Theorem~\ref{th:field}. Section~\ref{sec:open} discusses what remains open, in particular a negative field.

\section{Preliminaries}\label{sec:prelim}

The letters \(c,C\) denote constants in \((0,\infty)\) which depend on \(q\) only and may change from line to line. Dependence on other quantities is shown. We write \(A\asymp B\) for \(cB\le A\le CB\). Integer parts are omitted where they play no role. Boxes are \(\Lam_r(x)=x+\Lam_r\), and \(\partial\Lam_r\) is the set of vertices with \(|x|=r\). A \emph{lattice path} is a path of neighbouring vertices whether or not its edges are open, and a \emph{\(*\)-path} may also use diagonal steps. A path that crosses a rectangle meets the two sides it joins only at its endpoints.

\subsection{The critical random-cluster model}

Let \(1\le q<4\). For a finite set \(D\subset\Z^2\) let \(\partial D\) be the set of its vertices which have a neighbour outside \(D\). A boundary condition \(\xi\) is a partition of \(\partial D\). The random-cluster measure \(\phi^\xi_D\) gives to a configuration \(\om\) of open and closed edges of \(D\) a weight proportional to \(p^{o(\om)}(1-p)^{c(\om)}q^{k^\xi(\om)}\), where \(o\) and \(c\) count open and closed edges, \(k^\xi\) counts clusters after the vertices in each class of \(\xi\) are identified, and \(p=p_c=1-e^{-\beta_c}=\sqrt q/(1+\sqrt q)\). We write \(\phi^0\) for the free and \(\phi^1\) for the wired boundary condition, in which all of \(\partial D\) is one class. The measures \(\phi^0_{\Lam_n}\) and \(\phi^1_{\Lam_n}\) have the same limit \(\phi\), and all clusters are finite almost surely \cite{DST}. The dual edge \(e^*\) crosses the edge \(e\) and is called dual-open if \(e\) is closed. Under \(\phi\) the dual-open edges form a critical random-cluster model on \((\Z^2)^*=\Z^2+(\frac12,\frac12)\) with the same \(q\).

We use the standard facts for \(q\ge1\) \cite{Grimmett}: positive association (FKG), monotonicity in the boundary condition, in \(p\) and in the set \(D\), and the spatial Markov property. They hold on every finite graph, in particular for the graph with a ghost below. Besides these we use the following results.

\smallskip
\noindent\emph{Crossings} \cite[Theorem~2.1]{DM}. Rectangles of a fixed shape are crossed in either direction with probability in \([c,1-c]\), uniformly in their size and in the boundary conditions on a larger concentric rectangle, where \(c\) depends on the two shapes. Annuli \(\Lam_{2r}\setminus\Lam_r\) contain an open circuit around \(\Lam_r\) with probability at least \(c\) for free boundary conditions. The same holds for dual-open edges.

\smallskip
\noindent\emph{Crossings of quads} \cite[Theorem~1.2]{DMT}. Let \(D\) be a domain bounded by a simple lattice circuit, on which four points mark two opposite arcs. Let \(\ell\) be the extremal distance of the two arcs in \(D\). For every \(M\) there is \(\eta=\eta(M,q)>0\) such that, for all boundary conditions, the arcs are joined by an open path in \(D\) with probability at least \(\eta\) if \(\ell\le M\), and with probability at most \(1-\eta\) if \(\ell\ge1/M\). This is where \(q<4\) is needed. The same holds for dual domains and dual-open paths.

\smallskip
\noindent\emph{Mixing} \cite[(2.4)]{DMT}. If \(D\supset\Lam_R\) and \(A\) depends on the edges in \(\Lam_{R/2}\), then \(\phi^\xi_D[A]\asymp\phi[A]\) for all \(\xi\).

\smallskip
\noindent\emph{One arm} \cite[Propositions~2.2, 2.3 and (1.22)]{DM}. Let \(\pi(r,R)=\phi[\Lam_r\con\partial\Lam_R]\), and \(\pi(0)=1\). For \(1\le r\le R\),
\[
 c\,(r/R)^{1/2-c}\le\pi(r,R)\le C(r/R)^c,\qquad \pi(r)\pi(r,R)\asymp\pi(R),\qquad \phi[x\con y]\asymp\pi(|x-y|)^2 .
\]
It follows that for \(1\le r\le R\)
\begin{equation}\label{eq:pi}
 \pi(r)\le C\Bigl(\frac Rr\Bigr)^{1/2}\pi(R),\qquad r^2\pi(r)\le C\Bigl(\frac rR\Bigr)^{3/2}R^2\pi(R),
\end{equation}
and, by summation over the distance,
\begin{equation}\label{eq:sums}
 \sum_{x\in\Lam_r}\pi(|x|)\le Cr^2\pi(r),\qquad \sum_{x\in\Lam_r}\pi(|x|)^2\le Cr^2\pi(r)^2 .
\end{equation}

By \eqref{eq:pi} the length \(L(H)\) in \eqref{eq:L} is finite. As \(\pi(1)<1\) and \(H\le1\), we have \(L(H)\ge2\). Since \((L-1)^2\pi(L-1)<1/H\) and \(\pi\) does not increase,
\begin{equation}\label{eq:HL}
 1\le H\,L(H)^2\pi(L(H))\le4 .
\end{equation}
If \(H\le H'\le\lambda H\) and \(H'\le1\), then \(c(\lambda)L(H)\le L(H')\le L(H)\), again by \eqref{eq:pi}.

\subsection{The ghost}

Join a new vertex \(\fg\) to every vertex of \(D\) by a \emph{ghost edge}. Let \(\phi^\xi_{D,H}\) be the random-cluster measure on this graph where lattice edges have the parameter \(p_c\), ghost edges have the parameter \(1-e^{-H}\), and \(\xi\) is a partition of \(\partial D\cup\{\fg\}\). In \(\phi^0_{D,H}\) nothing is wired. In \(\phi^1_{D,H}\) all of \(\partial D\cup\{\fg\}\) is wired. For \(H=0\) all ghost edges are closed. The measures increase with \(H\). The words lattice edge, lattice path and lattice cluster refer to the graph without \(\fg\).

Write \(e^{H\1\{\sigma_x=1\}}=1+(e^H-1)\1\{\sigma_x=1\}\) and expand, as in \cite{ES}. For \(H\ge0\) all terms are nonnegative, and one obtains the Potts measure from the random-cluster measure as follows. All vertices joined to \(\fg\) have colour \(1\), and the other clusters get independent uniform colours. Free boundary conditions for the colours correspond to \(\phi^0_{D,H}\), and boundary colour \(1\) to \(\phi^1_{D,H}\).

A lattice cluster \(\cC\) that is not wired to \(\fg\) by \(\xi\) contributes \(1-e^{-H|\cC|}\) if one of its ghost edges is open, and \(q\,e^{-H|\cC|}\) if all of them are closed. So, given the lattice edges, these clusters are joined to \(\fg\) independently of each other with probability
\begin{equation}\label{eq:t}
 t(H|\cC|),\qquad t(u)=\frac{1-e^{-u}}{1+(q-1)e^{-u}} .
\end{equation}
Taking first the average over the colours, one finds
\begin{equation}\label{eq:cov}
 \Cov(\1\{\sigma_x=1\},\1\{\sigma_y=1\})=\frac{q-1}{q^2}\,\Prob[x\con y\not\con\fg]+\Bigl(\frac{q-1}q\Bigr)^2\Cov(\1\{x\con\fg\},\1\{y\con\fg\}),
\end{equation}
where \(x\con y\not\con\fg\) means that \(x\) and \(y\) are joined to each other and not to \(\fg\). The last term is nonnegative by FKG.

Finally, for \(q\in\{2,3\}\) let \(X\) be \(1\) with probability \(1/q\) and \(0\) otherwise, and let
\begin{equation}\label{eq:g}
 \gamma(u)=\E\,e^{u(X-1/q)}=\tfrac1q\,e^{-u/q}(e^u+q-1).
\end{equation}
Then \(\gamma\ge1\) by Jensen's inequality, and \(\log\gamma\) is convex with minimum at \(0\). For \(u\ge0\) we have \(\gamma(-u)\le\gamma(u)\). Indeed, with \(s=e^u+e^{-u}\),
\[
 \frac{d}{du}\log\frac{\gamma(u)}{\gamma(-u)}=\frac{2+(q-1)s}{1+(q-1)^2+(q-1)s}-\frac2q ,
\]
which is \(0\) at \(s=2\) and does not decrease in \(s\), as \((q-1)^2\ge1\). So
\begin{equation}\label{eq:gmon}
 \gamma(u)\le\gamma(v)\qquad\text{if }|u|\le v .
\end{equation}

\subsection{Loops and strands}\label{sec:strands}

For an edge \(e\) let \(T_e\) be the closed square whose corners are the two ends of \(e\) and the two ends of \(e^*\). In \(T_e\) we draw two disjoint arcs, each of which joins the midpoints of two adjacent sides and so cuts off one corner. If \(e\) is open, they cut off the two ends of \(e^*\). If \(e\) is closed, they cut off the two ends of \(e\). All these arcs together form the \emph{loops} of \(\om\), disjoint simple curves without ends. Under \(\phi\) they are almost surely closed. A loop has an open cluster on one side, its \emph{primal side}, and a dual-open cluster on the other. It meets no vertex, no open edge and no dual-open edge. The vertices next to a loop on its primal side, taken in the order along the loop, form a walk of open edges: consecutive ones are equal, or they are joined by an open edge along which the loop runs.

Let \(e'\) be the open one of \(e,e^*\), and \(e''\) the other. The two arcs in \(T_e\) cut off the two ends of \(e''\). We draw them so that each meets \(e''\) in one point, and call \(\vartheta_e\subset e''\) the segment between these two points. It meets no loop except at its ends.

Let \(Q_s(z)=z+(-s,s)^2\). For every integer \(n\ge0\) fix a number \(n^\circ\in(n+\frac14,n+\frac12)\) such that the squares \(\partial Q_{n^\circ}(z)\), \(z\in\Z^2\), cross all possible loops transversally, in finitely many points and never at a corner. For \(z\in\Z^2\) and integers \(1\le r<R\) let
\[
 A(z;r^\circ,R^\circ)=Q_{R^\circ}(z)\setminus\cl{Q_{r^\circ}(z)} .
\]
A \emph{cross-cut} of this annulus is an arc with one endpoint on the inner square, one on the outer square, and all other points in the annulus. Disjoint cross-cuts have a counterclockwise order. A \emph{crossing} by a loop is a piece of a loop which is a cross-cut. For an arc \(c\) of a loop let \(\sE(c)\) be the set of open edges \(e\) such that \(c\) contains an end of \(\vartheta_e\).

\begin{definition}[Four strands]\label{def:strands}
For \(z\in\Z^2\) and integers \(1\le r<R\) let \(\cA(z;r,R)\) be the event that there are four distinct crossings \(c_1,c_2,c_3,c_4\) of \(A(z;r^\circ,R^\circ)\) by loops of \(\om\), in counterclockwise order, such that the primal side of \(c_1\) and of \(c_3\) is the counterclockwise side, the primal side of \(c_2\) and of \(c_4\) is the clockwise side, and
\[
 \sE(c_1)\cap\sE(c_2)=\varnothing=\sE(c_3)\cap\sE(c_4) .
\]
\end{definition}

The event depends only on the edges \(e\) for which \(T_e\) meets the closed annulus.

So there are two sectors, from \(c_1\) to \(c_2\) and from \(c_3\) to \(c_4\), each with two open arms along its sides which use no common edge. They may have common vertices. This is why the condition is formulated with edges, and why a bound for arms with disjoint vertices would not be enough for us.

\begin{proposition}[{\cite[\BackboneProp]{PeiBackbone}}]\label{pr:strands}
Let \(1\le q<4\). There are \(\alpha>0\) and \(C<\infty\), depending on \(q\) only, such that for all \(z\in\Z^2\) and all integers \(1\le r<R\)
\[
 \phi[\cA(z;r,R)]\le C\Bigl(\frac rR\Bigr)^{2+\alpha}.
\]
\end{proposition}

The proof in \cite{PeiBackbone} uses Theorem~1.2, (2.4) and the half-plane bound (6.7) of \cite{DMT} and the one-arm bound of \cite[Proposition~2.2]{DM}, and no scaling limit. As said above, (6.7) is proved in \cite{DMT} only by a reference to \cite{CDH}. The proof in \cite{PeiBackbone} needs only some exponent larger than \(1\) in (6.7), instead of \(2\).

\section{A chain of large clusters at zero field}\label{sec:chain}

In this section \(1\le q<4\) and \(H=0\). Let \(S\) be a large integer and
\[
 R'=[-4S,4S]\times[2S,3S],\qquad R''=[-4.5S,4.5S]\times[1.5S,3.5S].
\]
A cluster is here a cluster of the configuration in \(R''\). Two clusters are \emph{adjacent} if a lattice edge joins them. All estimates hold for the measure \(\phi^\xi_{R''}\), uniformly in \(\xi\). Lemma~\ref{le:steps} is \cite[Lemma~7.8]{DMT}, and Lemma~\ref{le:chain} is a version of \cite[Theorem~7.5]{DMT}. We give full proofs for the reason explained in the introduction.

\begin{lemma}\label{le:steps}
Let \(T\) be the least number of closed edges on a lattice path in \(R'\) from its left to its right side. There is \(\eta=\eta(q)>0\) with \(\Prob(T\ge k)\le(1-\eta)^{k-1}\) for \(k\ge1\) and all large \(S\).
\end{lemma}

\begin{proof}
For \(j\ge0\) let \(A_j\) be the set of vertices of \(R'\) which can be reached from the left side by a path in \(R'\) with at most \(j\) closed edges. If \(T\ge k\), then for \(j=0,\dots,k-1\) the right side does not meet \(A_j\), so the dual edges between \(A_j\) and \(R'\setminus A_j\) contain a path from the top to the bottom of the dual rectangle \(R^*\) of \(R'\). An edge between \(A_j\) and its complement joins a vertex at distance exactly \(j\) to one at distance more than \(j\), in the sense of the number of closed edges, and it is closed. So these \(k\) dual paths \(\rho_0,\dots,\rho_{k-1}\) are dual-open and have no common edge, and each lies weakly to the right of the one before. They may be taken without repeated vertices.

Explore dual-open crossings greedily. Let \(\gamma_0\) be the leftmost dual-open crossing of \(R^*\) from top to bottom, and \(\gamma_{i+1}\) the leftmost one which lies weakly to the right of \(\gamma_i\) and has no edge in common with it. By induction \(\gamma_i\) exists for \(i\le k-1\) and lies weakly to the left of \(\rho_i\). Indeed, \(\rho_{i+1}\) lies weakly to the right of \(\rho_i\), hence of \(\gamma_i\). If it had an edge in common with \(\gamma_i\), this edge would lie on \(\rho_i\), which is between them, but \(\rho_i\) and \(\rho_{i+1}\) have no common edge. So \(\rho_{i+1}\) is a candidate for \(\gamma_{i+1}\).

It remains to show that, given \(\gamma_i\) and all edges to its left, \(\gamma_{i+1}\) exists with probability at most \(1-\eta\). Let \(D\) be the dual domain to the right of \(\gamma_i\) in the longer rectangle \([-4S,4.4S]\times[2S,3S]\subset R''\). It is bounded by \(\gamma_i\), the right side of the longer rectangle, which \(\gamma_i\) does not meet, and two arcs on the top and the bottom. The edges of \(D\) off \(\gamma_i\) have not been explored. Condition also on all edges outside \(D\). As \(\gamma_i\) is dual-open, the dual configuration in \(D\) off \(\gamma_i\) has the law of the dual random-cluster model on \(D\) with some boundary condition in which the vertices of \(\gamma_i\) are wired, restricted to the edges off \(\gamma_i\). If \(\gamma_{i+1}\) exists, it joins the top arc to the bottom arc in \(D\). Every curve in \(D\) between these arcs joins the top to the bottom of the longer rectangle, so their extremal distance in \(D\) is at least that of the top and the bottom of the longer rectangle, which is at least \(\frac1{10}\) for large \(S\). By the crossing estimate for quads the probability is at most \(1-\eta(10)\).
\end{proof}

The next lemma turns two clusters which are close and not adjacent into four strands. The configuration \(\om\) has the dual configuration \(\om^*\). Let \(v=-(\frac12,\frac12)\) and let \(\Theta(\om)=\om^*+v\), the dual configuration moved to \(\Z^2\). Its open edges are the translated dual-open edges of \(\om\). By self-duality and uniqueness \(\Theta(\om)\) has the law \(\phi\) if \(\om\) has.

\begin{lemma}[Two clusters give four strands]\label{le:two}
Let \(z\in\Z^2\), let \(m\ge1\) and \(n\ge m+4\) be integers, and let \(D\supset\Lam_{n+2}(z)\). Let \(\cC\ne\cC'\) be clusters of the configuration in \(D\), each of which contains an open path from \(\Lam_m(z)\) to a vertex outside \(\Lam_n(z)\). If no lattice edge in \(\Lam_{n+2}(z)\) joins \(\cC\) and \(\cC'\), then \(\Theta(\om)\in\cA(z;m+1,n-1)\). Here \(\om\) is extended to the edges outside \(D\) in any way.
\end{lemma}

\begin{proof}
Let \(z=0\) and \(A=A(0;m^\circ,n^\circ)\).

\emph{The two arms.} Take an open path in \(\cC\) as in the lemma, cut it after its last visit to \(\Lam_m\) and at its next exit from \(\Lam_n\), and remove its cycles. Along a lattice edge the norm is monotone between the norms of its ends. So the polygon meets \(\partial Q_{m^\circ}\) once, on its first edge, and \(\partial Q_{n^\circ}\) once, on its last edge, and the part \(\kappa\) between is a cross-cut of \(A\). Let \(\kappa'\) be the same for \(\cC'\). The two cross-cuts are disjoint, as the clusters are different, and they meet no loop.

\emph{A connection in a sector without crossings.} Let \(w,w'\) be two disjoint cross-cuts of \(A\), each of which is \(\kappa\), \(\kappa'\) or a crossing by a loop, and suppose that no crossing by a loop lies strictly between them in the sector \(V\) from \(w\) counterclockwise to \(w'\). We claim that a curve in \(\cl V\) joins an interior point of \(w\) to an interior point of \(w'\) and meets no loop except possibly at its two ends. The set \(\cl V\) is a closed disc. Its boundary consists of \(w\), \(w'\), an arc of the inner square and an arc of the outer square. Apart from \(w\) and \(w'\), the loops meet \(\cl V\) in finitely many disjoint arcs, closed curves and single points, and all of these are disjoint from \(w\) and \(w'\). None of them meets both squares, since it would contain a crossing. So their union, a closed set, has no component that meets both squares, and it does not separate \(w\) from \(w'\) in \(\cl V\). This proves the claim.

\emph{What such a curve means.} A curve in \(\cl A\) that meets no loop stays on the territory of one open or one dual-open cluster. If it starts on \(\kappa\), it passes only through parts of tiles \(T_e\) which belong to vertices and open edges. These tiles meet \(\cl A\), so the vertices have norm less than \(n^\circ+1<n+2\), and they are joined to \(\kappa\) by open edges in \(\Lam_{n+2}\). So they belong to \(\cC\).

\emph{The strands.} Let \(e_1,\dots,e_k\) be the crossings of \(A\) by loops in the sector from \(\kappa\) counterclockwise to \(\kappa'\), in this order. If \(k=0\), the claim gives a curve from \(\kappa\) to \(\kappa'\) which meets no loop, and then \(\cC=\cC'\), a contradiction. So \(k\ge1\). A curve from \(\kappa\) to \(e_1\) which meets no loop before its end shows that the clockwise side of \(e_1\), which faces \(\kappa\), is its primal side, and that a vertex of \(\cC\) lies next to \(e_1\) there. The vertices next to \(e_1\) on the primal side are joined to each other by open edges along \(e_1\), again in \(\Lam_{n+2}\). So all of them belong to \(\cC\). In the same way the counterclockwise side of \(e_k\) is its primal side, and all vertices next to \(e_k\) on this side belong to \(\cC'\). A crossing has only one primal side, so \(k\ge2\). Put \(c_1=e_1\) and \(c_2=e_k\).

Let \(g\) be a closed edge such that both \(c_1\) and \(c_2\) contain an end of \(\vartheta_g\subset g\). The two crossings are disjoint, so they contain different ends. The arc of \(T_g\) through one end of \(\vartheta_g\) cuts off one end of the edge \(g\), and the arc through the other end cuts off the other. So one end of \(g\) lies next to \(c_1\) on its primal side and belongs to \(\cC\), and the other lies next to \(c_2\) on its primal side and belongs to \(\cC'\). Both have norm less than \(n+2\). So \(g\) joins \(\cC\) and \(\cC'\) in \(\Lam_{n+2}\), which is excluded.

In the sector from \(\kappa'\) counterclockwise to \(\kappa\) we find in the same way a first crossing \(c_3\), with vertices of \(\cC'\) on its clockwise side, and a last crossing \(c_4\), with vertices of \(\cC\) on its counterclockwise side, and there is no closed edge \(g\) such that both contain an end of \(\vartheta_g\).

\emph{Exchange of colours.} The loops of \(\Theta(\om)\) are those of \(\om\) translated by \(v\), with the two sides exchanged, and a closed edge \(g\) of \(\om\) becomes the open edge \(g^*+v\) of \(\Theta(\om)\). So the translates of \(c_1,\dots,c_4\) are crossings of \(A+v\) by loops of \(\Theta(\om)\), in counterclockwise order. The primal side of \(c_1+v\) and \(c_3+v\) is the counterclockwise side, that of \(c_2+v\) and \(c_4+v\) is the clockwise side, and \(\sE(c_1+v)\cap\sE(c_2+v)=\varnothing=\sE(c_3+v)\cap\sE(c_4+v)\).

As \(m^\circ+\frac12<(m+1)^\circ\) and \((n-1)^\circ+\frac12<n^\circ\), the closed annulus between \(\partial Q_{(m+1)^\circ}\) and \(\partial Q_{(n-1)^\circ}\) lies in \(A+v\). Replace each \(c_i+v\) by its part from the last point in \(\cl{Q_{(m+1)^\circ}}\) to the next point on \(\partial Q_{(n-1)^\circ}\). These parts are crossings of \(A(0;(m+1)^\circ,(n-1)^\circ)\) with the same order (\cite[Lemma~5.4]{PeiBackbone}, which also holds for nested squares with different centres) and the same sides, and the sets \(\sE\) do not grow. So \(\Theta(\om)\in\cA(0;m+1,n-1)\).
\end{proof}

\begin{lemma}[Large adjacent clusters]\label{le:chain}
For every \(\eps>0\) there are \(k_0\), \(a>0\) and \(S_0\) such that for \(S\ge S_0\) the following holds with probability at least \(1-\eps\). There are clusters \(\cC_1,\dots,\cC_k\) with \(k\le k_0\), all of diameter at least \(aS\) and all meeting \(R'\), such that \(\cC_i\) and \(\cC_{i+1}\) are adjacent, \(\cC_1\) has a vertex with \(x_1\le-3.5S\) and \(\cC_k\) has one with \(x_1\ge3.5S\).
\end{lemma}

\begin{proof}
By Lemma~\ref{le:steps} there is \(k_1\ge1\) with \(\Prob(T>k_1)\le\eps/2\). Suppose \(T\le k_1\), and take a path in \(R'\) from left to right with \(T\) closed edges. Its open pieces, some of which may be single vertices, lie in clusters \(\cD_0,\dots,\cD_T\), and consecutive ones are equal or adjacent.

Let \(\frac18=a_0>a_1>\dots>a_{k_1+2}>0\), to be chosen. The \(k_1+2\) intervals \([a_{j+1}S,a_jS)\) are disjoint, so at least one of them contains no diameter of a cluster \(\cD_i\). Fix such a \(j\). Call \(\cD_i\) \emph{big} if its diameter is at least \(a_jS\). The other ones have diameter less than \(a_{j+1}S\). Let \(d_j=4(k_1+1)a_{j+1}S\), and let \(S_0\) be such that \(a_{k_1+2}S_0\ge1\). We require \(d_j\le a_jS/100\). Between two consecutive big clusters the path runs through at most \(k_1+1\) small clusters and at most \(k_1+2\) further edges, so the endpoints of this part have distance at most \(d_j\). The same holds before the first and after the last big cluster. Since \(d_j<S/2\), there is a big cluster, the first one has a vertex with \(x_1\le-3.5S\), and the last one has a vertex with \(x_1\ge3.5S\).

Let \(\cC\ne\cC'\) be two consecutive big clusters which are not adjacent. There are \(u\in\cC\) and \(u'\in\cC'\) in \(R'\) with \(|u-u'|\le d_j\). Let \(z\) be a point of a grid of mesh \(d_j\) with \(|z-u|\le d_j\), so that \(u,u'\in\Lam_{2d_j}(z)\). Let \(r=a_jS/4\). Both clusters have diameter at least \(4r\), so each has a vertex at distance at least \(2r\) from \(u\) or \(u'\) respectively, hence outside \(\Lam_r(z)\). As \(r\le S/32\), the box \(\Lam_{r+2}(z)\) lies in \(R''\). By Lemma~\ref{le:two}, \(\Theta(\om)\in\cA(z;2d_j+1,r-1)\).

This event depends on edges in \(\Lam_{S/16}(z)\), and \(\Lam_{S/4}(z)\subset R''\). By mixing its probability under \(\phi^\xi_{R''}\) is at most a constant times its probability under \(\phi\), which is at most \(C(d_j/r)^{2+\alpha}\) by Proposition~\ref{pr:strands}. There are at most \(C(S/d_j)^2\) grid points. So the probability that some pair of consecutive big clusters is not adjacent is at most
\[
 C\sum_{j=0}^{k_1+1}\Bigl(\frac S{d_j}\Bigr)^2\Bigl(\frac{d_j}{a_jS}\Bigr)^{2+\alpha}
 \le C(k_1)\sum_{j=0}^{k_1+1}a_j^{-2-\alpha}a_{j+1}^{\alpha} .
\]
Choose \(a_1,a_2,\dots\) one after the other such that this is at most \(\eps/2\). Outside these events the big clusters form the chain, with \(a=a_{k_1+1}\) and \(k_0=k_1+1\).
\end{proof}

\begin{lemma}[Large clusters have many vertices]\label{le:mass}
For all \(a,\eps>0\) there are \(m_0>0\) and \(S_0\) such that for \(S\ge S_0\), with probability at least \(1-\eps\), every cluster which meets \(R'\) and has diameter at least \(aS\) has at least \(m_0S^2\pi(S)\) vertices.
\end{lemma}

\begin{proof}
We may assume \(a\le1\). Let \(\rho=aS/16\). A cluster as in the lemma contains a vertex in \(\Lam_\rho(z)\) for some \(z\) in a grid of mesh \(\rho\) and a vertex outside \(\Lam_{2\rho}(z)\). It therefore contains an open crossing, in the short direction, of one of the four rectangles of size \(\rho\times4\rho\) which cover \(\Lam_{2\rho}(z)\setminus\Lam_\rho(z)\). There are at most \(Ca^{-2}\) such rectangles, and their neighbourhoods of width \(\rho\) lie in \(R''\). So it is enough to consider one of them, \(Q=[0,\rho]\times[0,4\rho]\) after a rotation and translation, and to show the following for every integer \(n\ge1\). There is \(c_n>0\) such that for large \(\rho\), with probability at least \(1-C(1-c)^n\), every cluster that contains an open left-right crossing of \(Q\) has at least \(c_n\rho^2\pi(\rho)\) vertices.

\emph{Exploration.} In this proof the edges on the two vertical sides of \(Q\) do not belong to \(Q\). A path that crosses \(Q\) does not use them. Explore the crossing clusters of \(Q\) from below: \(\Gamma_1\) is the lowest open left-right crossing, \(\beta_1\) the lowest dual-open path from left to right above \(\Gamma_1\), \(\Gamma_2\) the lowest open crossing above \(\beta_1\), and so on. Two different clusters of \(Q\) which cross it are separated by a dual-open path from left to right, so every such cluster contains one of the \(\Gamma_i\). When \(\Gamma_i\) or \(\beta_i\) has been found, no edge above it has been explored.

Given \(\beta_i\), let \(U\) be the dual domain above \(\beta_i\) in the higher rectangle \([0,\rho]\times[0,5\rho]\). Its extremal distance from \(\beta_i\) to the top is at most that from the bottom to the top of the higher rectangle, since every curve of the latter kind contains one of the former. So it is at most \(6\), and a dual-open path in \(U\) from \(\beta_i\) to the top exists with conditional probability at least some \(\eta>0\). On this event there is no open left-right crossing of \(Q\) above \(\beta_i\). So \(\Gamma_i\) exists with probability at most \((1-\eta)^{i-1}\).

\emph{Vertices joined to \(\Gamma_i\).} Fix \(i\) and condition on \(\Gamma_i\) and on the edges below it. Divide \([0,\rho]\) into \(n\) intervals of length \(\rho/n\), and put \(b=\rho/(100n)\). For \(l=1,\dots,n\) let \(u_l=(x_l,y_l)\) be a highest vertex of \(\Gamma_i\) with \(x_l\) in the middle third of the \(l\)-th interval. The boxes \(\Lam_{3b}(u_l)\) are disjoint and do not meet the vertical sides of \(Q\). One of the two intervals \(x_l+[\frac b4,\frac b2]\) and \(x_l-[\frac b4,\frac b2]\) lies in the same middle third. Let \(Q_l\) be the product of this interval with \(y_l+[\frac b4,\frac b2]\). By the choice of \(u_l\) it lies above \(\Gamma_i\).

Let \(E_l\) be the set of edges in \(\Lam_{3b}(u_l)\) which lie above \(\Gamma_i\), and let \(\om'_l\) be independent configurations with laws \(\phi^0_{\Lam_{3b}(u_l)}\). Edges above and below \(\Gamma_i\) meet only at vertices of \(\Gamma_i\). So the law of \(\om'_l\) on \(E_l\) is dominated by the random-cluster law on \(E_l\) in which the vertices of \(\Gamma_i\) are wired. This in turn is dominated by the conditional law of \(\om\) on \(E_l\) given all other edges, as \(\Gamma_i\) is open. Taking the \(l\) one after the other, we can couple \(\om\) and the \(\om'_l\) such that \(\om\ge\om'_l\) on \(E_l\) for all \(l\).

Let \(X_l\) be the event that in \(\om'_l\)
\begin{enumerate}
\item[(1)] there is an open circuit \(O\) around \(\Lam_b(u_l)\) in \(\Lam_{2b}(u_l)\setminus\Lam_b(u_l)\), and
\item[(2)] at least \(c_1b^2\pi(b)\) vertices of \(Q_l\) are joined to \(\partial\Lam_{2b}(u_l)\) in \(\Lam_{2b}(u_l)\).
\end{enumerate}
\emph{On \(X_l\) the vertices in (2) are joined to \(\Gamma_i\) in \(\om\).} Follow the open path of \(\om'_l\) from such a vertex \(x\). If it meets \(\Gamma_i\), its part up to the first such vertex uses edges of \(E_l\) only, and is open in \(\om\). If it does not, it stays above \(\Gamma_i\) and meets \(O\) at a vertex \(w\). The path \(\Gamma_i\) contains \(u_l\) and leaves \(\Lam_{2b}(u_l)\), so it meets \(O\). Follow \(O\) from \(w\) to the first vertex on \(\Gamma_i\). This part uses edges of \(E_l\) only, and is open in \(\om\).

\emph{The probability of \(X_l\) is at least \(c\).} For \(x\in Q_l\) we have \(\Prob[x\con\partial\Lam_{2b}(u_l)]\ge c\pi(b)\) in \(\om'_l\). Indeed, with probability at least \(c\) there is an open circuit around \(\Lam_{2b}(u_l)\) in \(\Lam_{3b}(u_l)\). Given the outermost one, the law inside is wired and dominates \(\phi\), and \(\phi[x\con\partial\Lam_{4b}(x)]\ge c\pi(b)\). For \(x,y\in Q_l\) at distance \(k\ge1\) the probability that both are joined to \(\partial\Lam_{2b}(u_l)\) is at most its value under \(\phi\). This is at most \(C\pi(k)^2\pi(k,b)\le C\pi(k)\pi(b)\), by mixing for the two boxes of radius \(k/3\) around \(x\) and \(y\) and the annulus around both. Let \(Z\) be the number of vertices in (2). By \eqref{eq:sums} \(\E[Z^2]\le C(b^2\pi(b))^2\), and by FKG and the crossing estimate for the event (1) \(\E[Z\1_{(1)}]\ge cb^2\pi(b)\). By the second moment method \(\Prob(X_l)\ge c\) if \(c_1\) is small.

So the cluster of \(\Gamma_i\) has fewer than \(c_1b^2\pi(b)\) vertices with conditional probability at most \((1-c)^n\). The boxes \(\Lam_{3b}(u_l)\) lie in \(R''\). Sum over \(i\) with the weights \((1-\eta)^{i-1}\) and use \(\pi(b)\ge\pi(\rho)\). This gives the claim for \(Q\). Finally \(\rho^2\pi(\rho)\ge(a/16)^2S^2\pi(S)\).
\end{proof}

Let \(D_S=\Lam_{5S}\setminus\Lam_S\), with all lattice edges between its vertices. For an integer \(K_0\) and \(m>0\) let \(E_S(K_0,m)\) be the event that there are at most \(K_0\) clusters of the configuration in \(D_S\), each with at least \(m\) vertices, whose union contains the vertices of a lattice circuit around \(\Lam_S\).

\begin{proposition}\label{pr:circuit}
Let \(1\le q<4\). The event \(E_S(K_0,m)\) is increasing. For every \(\eps>0\) there are \(K_0\), \(m_0>0\) and \(S_0\) such that \(\phi^\xi_{D_S}[E_S(K_0,m_0S^2\pi(S))]\ge1-\eps\) for all \(S\ge S_0\) and all \(\xi\).
\end{proposition}

\begin{proof}
If an edge is opened, a cluster stays the same or two of them merge. So the number of clusters needed does not grow, their sizes do not decrease, and the circuit is still there.

Apply Lemmas~\ref{le:chain} and~\ref{le:mass} to \(R''\) and to its images under rotations by multiples of \(90\) degrees. They lie in \(D_S\), and clusters of \(R''\) are contained in clusters of \(D_S\). In \(R''\), adjacent clusters and the open edges in them give a lattice path in the union of the chain, from a vertex with \(x_1\le-3.5S\) to one with \(x_1\ge3.5S\) and with \(x_2\in[1.5S,3.5S]\). In the rectangle on the right there is one from \(x_2\le-3.5S\) to \(x_2\ge3.5S\) with \(x_1\in[1.5S,3.5S]\). The first contains a left-right crossing of the square \([1.5S,3.5S]^2\) and the second a crossing from bottom to top. So they have a common vertex. The same holds at the other three corners, and the union of the four paths contains a circuit around \(\Lam_S\). So we can take \(4k_0\) for \(K_0\).
\end{proof}

It matters that all this happens at one scale. Circuits from many scales have a failure probability which is only a power of the ratio of the largest scale to the smallest, and this is not enough for the Peierls argument below.

\section{Exponential decay in the field}\label{sec:decay}

From now on \(q\in\{2,3\}\). For a finite set \(D\supset\Lam_m\) let \(V_\fg(D\setminus\Lam_m)\) be the set of vertices of \(D\setminus\Lam_m\) which are joined to \(\fg\) by a path that uses only lattice edges between vertices of \(D\setminus\Lam_m\) and one of their ghost edges. Let \(\cG(m,D)\) be the event that \(V_\fg(D\setminus\Lam_m)\) contains a lattice circuit around \(\Lam_m\). It is increasing.

\begin{proposition}\label{pr:peierls}
There are \(K\in\mathbb N\) and \(c,C\in(0,\infty)\), depending on \(q\) only, such that with \(S=K\,L(H)\)
\[
 \phi^\xi_{\Lam_{m+nS},H}\bigl[\cG(m,\Lam_{m+nS})^c\bigr]\le C\Bigl(1+\frac mS\Bigr)e^{-cn}
\]
for all \(H\in(0,1]\), all integers \(m\ge0\) and \(n\ge1\), and all \(\xi\).
\end{proposition}

\begin{proof}
\emph{One block.} Let \(G_S\) be the event that some lattice circuit around \(\Lam_S\) in \(D_S\) consists of vertices which are joined to \(\fg\) in \(D_S\), with ghost edges of \(D_S\). Let \(\eps>0\) and take \(K_0,m_0,S_0\) from Proposition~\ref{pr:circuit} for \(\eps/2\). The event \(G_S\) is increasing, so its probability is smallest for \(\xi=0\). By monotonicity in \(H\) the event \(E_S(K_0,m_*)\) with \(m_*=m_0S^2\pi(S)\) has \(\phi^0_{D_S,H}\)-probability at least \(1-\eps/2\) if \(S\ge S_0\). Given the lattice edges, by \eqref{eq:t} the at most \(K_0\) clusters are all joined to \(\fg\) with probability at least \(t(Hm_*)^{K_0}\). By \eqref{eq:pi} and \eqref{eq:HL},
\[
 Hm_*\ge cm_0(S/L)^{3/2}HL^2\pi(L)\ge cm_0K^{3/2}.
\]
So for \(K\) large, depending on \(\eps\) and \(q\) only, \(\phi^\xi_{D_S,H}[G_S]\ge1-\eps\) for all \(\xi\) and all \(H\in(0,1]\).

\emph{Peierls sum.} For \(z\in\Z^2\) let \(G^z\) be the translate of \(G_S\) by \(Sz\). Suppose that \(\cG=\cG(m,\Lam_{m+nS})\) fails. Then there is a \(*\)-path of vertices not in \(V_\fg(\Lam_{m+nS}\setminus\Lam_m)\) from distance \(m+1\) to distance \(m+nS\) from the origin. For a vertex \(y\) on it with \(m+7S\le|y|\le m+(n-7)S\) let \(z(y)\) be such that \(|Sz(y)-y|\le S/2\). Then \(\Lam_{5S}(Sz(y))\subset\Lam_{m+nS}\setminus\Lam_m\), and the \(*\)-path leaves this box. A \(*\)-path from \(\Lam_S(Sz(y))\) to the outside of \(\Lam_{5S}(Sz(y))\) has a vertex in common with every lattice circuit around the smaller box in the larger one. So \(G^{z(y)}\) fails. For consecutive vertices \(y\) the points \(z(y)\) are equal or \(*\)-neighbours. So if \(n\ge32\), there is a \(*\)-connected set of \(M=\lceil n/2\rceil\) points \(z\), for all of which \(G^z\) fails, and which contains one of at most \(C(1+m/S)\) given points. The number of such sets is at most \(C(1+m/S)C_0^M\) with a universal \(C_0\). Each of them contains at least \(M/441\) points at mutual distance at least \(11\). Their annuli are disjoint and have no common edges. By the Markov property and the bound for one block, uniform in \(\xi\), all of them are bad with probability at most \(\eps^{M/441}\). Fix \(\eps\) with \(C_0\eps^{1/441}\le\frac12\). This proves the proposition for \(n\ge32\). For smaller \(n\) it is trivial.
\end{proof}

The next lemma is modelled on \cite[Lemma~11]{CJN1}.

\begin{lemma}\label{le:dom}
Let \(D\supset\Lam_m\) be finite, let \(A\) be an increasing event which depends on the lattice edges between vertices of \(\Lam_m\) and their ghost edges, and let \(\cG=\cG(m,D)\). Then
\[
 \phi^0_{D,H}(A\cap\cG)\ge\phi^0_{D,H}(\cG)\,\phi^1_{D,H}(A).
\]
\end{lemma}

\begin{proof}
On \(\cG\) let \(\Gamma^*\) be the outermost lattice circuit around \(\Lam_m\) in \(V_\fg=V_\fg(D\setminus\Lam_m)\). Fix a circuit \(\Gamma\). Let \(E_{\rm in}\) consist of the lattice edges with at least one end strictly inside \(\Gamma\) and the ghost edges of the vertices strictly inside, and let \(E_{\rm out}\) contain all other edges of \(D\cup\{\fg\}\). We write \(\om=(\om_{\rm in},\om_{\rm out})\).

(1) \emph{If \((\om_{\rm in},\om_{\rm out})\in\{\Gamma^*=\Gamma\}\) and \(\om'_{\rm in}\ge\om_{\rm in}\), then \((\om'_{\rm in},\om_{\rm out})\in\{\Gamma^*=\Gamma\}\).} The set \(V_\fg\) grows, so it still contains \(\Gamma\). Let \(v\) be a vertex strictly outside \(\Gamma\) which is joined to \(\fg\) after the change. If the path uses an edge of \(E_{\rm in}\), then before this edge it meets \(\Gamma\) at some \(u\), and its part from \(v\) to the first such \(u\) uses edges of \(E_{\rm out}\) only. As \(u\) was in \(V_\fg\) before the change, so was \(v\). So \(V_\fg\) is the same outside \(\Gamma\) as before. The new outermost circuit encloses \(\Gamma\), so its vertices lie on \(\Gamma\) or strictly outside, and it was already in \(V_\fg\) before the change. So it is \(\Gamma\).

(2) \emph{On \(\{\Gamma^*=\Gamma\}\) the weight is a product.} All vertices of \(\Gamma\) are joined to \(\fg\). A cluster that does not contain \(\fg\) has no vertex on \(\Gamma\), so it lies strictly inside or strictly outside. The number of these clusters is therefore \(k_{\rm in}(\om_{\rm in})+k_{\rm out}(\om_{\rm out})\), where both numbers are computed with \(\Gamma\) wired to \(\fg\).

Let \(\phi^w_{\rm in}\) and \(\phi^w_{\rm out}\) be the random-cluster measures on \(E_{\rm in}\) and \(E_{\rm out}\) with \(\Gamma\) wired to \(\fg\). By (2) the probability of \(\om_{\rm in}\) and \(\Gamma^*=\Gamma\) is proportional to \(\phi^w_{\rm in}(\om_{\rm in})f(\om_{\rm in})\), where \(f(\om_{\rm in})\) is the \(\phi^w_{\rm out}\)-probability of the set of all \(\om_{\rm out}\) with \((\om_{\rm in},\om_{\rm out})\in\{\Gamma^*=\Gamma\}\). By (1) \(f\) is increasing. The event \(A\) depends on edges of \(E_{\rm in}\) only, so FKG gives
\[
 \phi^0_{D,H}(A\mid\Gamma^*=\Gamma)=\frac{\phi^w_{\rm in}[\1_Af]}{\phi^w_{\rm in}[f]}\ge\phi^w_{\rm in}(A)\ge\phi^1_{D,H}(A).
\]
The last step is monotonicity in the boundary condition. Sum over \(\Gamma\).
\end{proof}

\begin{proposition}\label{pr:tv}
Let \(D\supset\Lam_m\) be finite. For every \(\xi\) the laws of the edges between vertices of \(\Lam_m\) and of their ghost edges under \(\phi^\xi_{D,H}\) and \(\phi^0_{D,H}\) have total variation distance at most \(\phi^0_{D,H}[\cG(m,D)^c]\).
\end{proposition}

\begin{proof}
The density of \(\phi^\xi_{D,H}\) with respect to \(\phi^0_{D,H}\) is a constant times \(q^{k^\xi-k^0}\). When an edge is opened, \(k^\xi\) drops by one only if \(k^0\) does. So the density is increasing. The density \(\varrho\) of the two laws on \(\Lam_m\) is its conditional expectation under \(\phi^0_{D,H}\), and it is also increasing, because the conditional law of the other edges increases with the configuration in \(\Lam_m\). So \(A=\{\varrho>1\}\) is an increasing event, and the distance is
\[
 \phi^\xi_{D,H}(A)-\phi^0_{D,H}(A)\le\phi^1_{D,H}(A)-\phi^0_{D,H}(A)\le\phi^1_{D,H}(A)\bigl(1-\phi^0_{D,H}(\cG(m,D))\bigr)
\]
by Lemma~\ref{le:dom}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:lattice}(i) and (ii)]
(i) Let \(M<M'\). Given the edges outside \(\Lam_M\), the law of the edges in \(\Lam_M\) under \(\phi^\xi_{\Lam_{M'},H}\) is \(\phi^{\xi'}_{\Lam_M,H}\) for some \(\xi'\). By Propositions~\ref{pr:peierls} and~\ref{pr:tv} the laws of the edges in \(\Lam_m\) under \(\phi^\xi_{\Lam_M,H}\) form a Cauchy sequence in \(M\), uniformly in \(\xi\). So they converge to a limit which does not depend on \(\xi\). On the event \(\cG(m,\Lam_M)\) the partition of \(\Lam_m\) into clusters and the set of its vertices joined to \(\fg\) are functions of the edges in \(\Lam_M\), since a path that leaves \(\Lam_M\) meets a vertex which is joined to \(\fg\) in \(\Lam_M\). So the laws of the colours in \(\Lam_m\) converge as well. We write \(\phi_H\) for the limit of the random-cluster measures. The same argument works for other sequences of sets that increase to \(\Z^2\).

(ii) Let \(S=K\,L(H)\). For \(d<3S\) there is nothing to prove. Let \(n=\lfloor d/(3S)\rfloor\) and \(m_i=m+inS\) for \(i=1,2,3\). Let \(\cG_1=\cG(m,\Lam_{m_1})\) and \(\cG_2=\cG(m_2,\Lam_{m_3})\). By Proposition~\ref{pr:peierls} both fail with probability at most \(C(1+m/S+n)e^{-cn}\). On \(\cG_1\) the clusters in \(\Lam_m\), and which of them are joined to \(\fg\), are functions of the edges in \(\Lam_{m_1}\). On \(\cG_2\) the clusters outside \(\Lam_{m_3}\) are functions of the edges that are not in \(\Lam_{m_2}\), since a path through \(\Lam_{m_2}\) meets vertices which are joined to \(\fg\) outside \(\Lam_{m_2}\). On both events a cluster that meets \(\Lam_m\) and the outside of \(\Lam_{m_3}\) contains \(\fg\), so the colours used inside and outside are independent. Hence there are functions \(f\) of the edges in \(\Lam_{m_1}\) and \(f'\) of the edges not in \(\Lam_{m_2}\), with values in \([0,1]\), such that \(\mu_H(E\cap F)\), \(\mu_H(E)\) and \(\mu_H(F)\) differ from \(\phi_H[ff']\), \(\phi_H[f]\) and \(\phi_H[f']\) by at most \(C(1+m/S+n)e^{-cn}\). Given the edges outside \(\Lam_{m_2}\), the law of the edges in \(\Lam_{m_1}\) differs from a fixed law by at most \(C(1+m/S+n)e^{-cn}\) in total variation, by Propositions~\ref{pr:peierls} and~\ref{pr:tv} with \(m_1\) in place of \(m\). So \(|\phi_H[ff']-\phi_H[f]\phi_H[f']|\) has a bound of the same form. The factor \(n\) can be absorbed by a smaller \(c\).
\end{proof}

With \(m=0\), (ii) gives \(|\Cov_{\mu_H}(\1\{\sigma_x=i\},\1\{\sigma_y=j\})|\le Ce^{-c|x-y|/L(H)}\), and so \(m(H)\ge c/L(H)\).

\section{Exponential moments}\label{sec:moments}

For a real function \(f\) on a finite set \(D\) and a colour \(j\) let \(M^{(j)}_f=\sum_{x\in D}f(x)(\1\{\sigma_x=j\}-\frac1q)\). We write \(\E^\xi_{D,H}\) for the expectation over the edges, with law \(\phi^\xi_{D,H}\), and the colours. The uniform estimate behind this section is Lemma~8.5 of \cite{DM}. Together with the crossing estimates it gives \(\eps_0>0\) with
\begin{equation}\label{eq:DM}
 \phi^1_{\Lam_r,H}[0\con\partial\Lam_r\text{ by lattice edges}]\le C\pi(r)\qquad\text{if }Hr^2\pi(r)\le\eps_0 .
\end{equation}
Whether \(\fg\) is wired to the boundary here or not changes probabilities by a factor at most \(q\).

\begin{lemma}\label{le:small}
There is \(\eps_1>0\) with the following property. Let \(N\ge1\), let \(B\) be a rectangle with side lengths between \(N\) and \(2N\), and let \(HN^2\pi(N)\le\eps_1\). Then \(\E^1_{B,0}[e^{HM^{(1)}_1}]\le\exp(CHN^2\pi(N))\). Here \(M^{(1)}_1\) is \(M^{(1)}_f\) with \(f=1\), and vertices wired to \(\fg\) have colour \(1\).
\end{lemma}

\begin{proof}
For \(0\le s\le H\) the derivative of \(\log\E^1_{B,0}[e^{sM^{(1)}_1}]\) in \(s\) is \(\E^1_{B,s}[M^{(1)}_1]=(1-\frac1q)\sum_{x\in B}\phi^1_{B,s}[x\con\fg]\). Let \(x\in B\) and let \(r\) be half of its distance to \(\partial B\). If \(x\con\fg\), then either \(x\) is joined to \(\partial\Lam_r(x)\) by lattice edges, or it is joined in \(\Lam_r(x)\) to some \(y\) whose ghost edge is open. The conditions in \eqref{eq:DM} hold at all scales up to \(N\) if \(\eps_1\) is small, by \eqref{eq:pi}. So the first event has probability at most \(C\pi(r)\). A ghost edge is open with probability at most \(s\) given all other edges. If \(x\) and \(y\) are joined in \(\Lam_r(x)\) and \(|x-y|=k\), then each of them is joined to the boundary of the box of radius \((k-1)/2\) around it. These two boxes are disjoint and lie in \(B\), so by \eqref{eq:DM} and the Markov property this has probability at most \(C\pi(k)^2\). So the second event has probability at most \(Cs\sum_{y\in\Lam_r(x)}\pi(|x-y|)^2\le Csr^2\pi(r)^2\le C\pi(r)\), by \eqref{eq:sums}. Together \(\phi^1_{B,s}[x\con\fg]\le C\pi(r)\). By \eqref{eq:pi} the sum over \(x\in B\) is at most \(CN^2\pi(N)\). Integrate over \(s\in[0,H]\).
\end{proof}

For a configuration in \(D\) and \(H>0\) let \(\cC_\fg\) be the set of vertices joined to \(\fg\), and let
\[
 F_H=e^{(1-\frac1q)H|\cC_\fg|}\prod_{\cC\not\ni\fg}\gamma(H|\cC|).
\]
The product runs over the clusters that do not contain \(\fg\), and \(\gamma\) is the function \eqref{eq:g}.

\begin{lemma}\label{le:moments}
Let \(M\ge1\) and let \(\xi\) be any boundary condition.
\begin{enumerate}
\item[(a)] If \(0<H\le1\), then \(1\le\E^\xi_{\Lam_M,0}[F_H]\le\exp\bigl(C(1+M/L(H))^2\bigr)\).
\item[(b)] Let \(H\ge0\), \(H'>0\) and \(\bar H=H+H'\le1\). If \(|f|\le H'\), then for every colour \(j\)
\[
 \E^\xi_{\Lam_M,H}\bigl[e^{M^{(j)}_f}\bigr]\le\exp\bigl(C(1+M/L(\bar H))^2\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The lower bound holds as \(\gamma\ge1\). For the upper bound we first show that \(F_H\) does not decrease when clusters merge. For \(a,b\ge0\), \(\gamma(a+b)\ge\gamma(a)\gamma(b)\) means \(q(e^{a+b}+q-1)\ge(e^a+q-1)(e^b+q-1)\), and the difference of the two sides is \((q-1)(e^a-1)(e^b-1)\ge0\). If a cluster merges with that of \(\fg\), we use \(e^{(1-1/q)a}\ge\gamma(a)\), which is \(e^a\ge\frac1q(e^a+q-1)\). So we may add wirings, and by FKG also pass to larger boundary conditions. Both increase the expectation of \(F_H\).

Let \(c_2>0\) be small, and \(N=c_2L(H)\). By \eqref{eq:pi} and \eqref{eq:HL} we can choose \(c_2\) such that \(Hr^2\pi(r)\le\eps_1\) for all \(1\le r\le N\). Suppose first that \(1\le N\le2M\). Divide \(\Lam_M\) by horizontal and vertical lines into rectangles with side lengths between \(N\) and \(2N\), and wire all vertices on these lines and on \(\partial\Lam_M\) to \(\fg\). The rectangles become independent. All factors of \(F_H\) are at least \(1\), so \(F_H\) is at most the product of the functions \(F_H\) of the rectangles, where vertices on common sides are counted more than once. For one rectangle \(B\), \(\E^1_{B,0}[F_H]=\E^1_{B,0}[e^{HM_1^{(1)}}]\le C\) by Lemma~\ref{le:small}, since for \(f=H\) the average of \(e^{M_f^{(1)}}\) over the colours is exactly \(F_H\). There are at most \(C(M/L(H))^2\) rectangles. If \(N\ge1\) and \(N>2M\), wire \(\partial\Lam_M\) to \(\fg\) and use Lemma~\ref{le:small} with \(2M\) for \(N\). If \(N<1\), then \(L(H)\le1/c_2\), and \(F_H\le e^{H|\Lam_M|}\le\exp(CM^2)\).

(b) Let first \(H=0\). Given the lattice edges, the average of \(e^{M^{(j)}_f}\) over the colours is a product over the clusters. A cluster \(\cC\not\ni\fg\) contributes \(\gamma(\sum_\cC f)\le\gamma(H'|\cC|)\), by \eqref{eq:gmon}. If \(j=1\), the cluster of \(\fg\) contributes at most \(e^{(1-1/q)H'|\cC_\fg|}\). If \(j\ne1\), it contributes at most \(e^{H'|\cC_\fg|/q}\), which is not larger, as \(q\ge2\). So the average is at most \(F_{H'}\), and (a) applies.

For \(H>0\) write
\[
 \E^\xi_{\Lam_M,H}\bigl[e^{M^{(j)}_f}\bigr]=\frac{\E^\xi_{\Lam_M,0}\bigl[e^{HM^{(1)}_1+M^{(j)}_f}\bigr]}{\E^\xi_{\Lam_M,0}\bigl[e^{HM^{(1)}_1}\bigr]} .
\]
The denominator is at least \(1\), since it is \(\E^\xi_{\Lam_M,0}[F_H]\). If \(j=1\), the exponent in the numerator is \(M^{(1)}_{H+f}\) with \(|H+f|\le\bar H\), and the case \(H=0\) applies. Let \(j\ne1\). The cluster of \(\fg\) contributes at most \(e^{(1-1/q)H|\cC_\fg|+H'|\cC_\fg|/q}\le e^{(1-1/q)\bar H|\cC_\fg|}\). For a cluster \(\cC\not\ni\fg\) put \(a=|\cC|\) and \(v=\sum_\cC f\), so \(|v|\le H'a\), and let \(\sigma\) be its colour. By H\"older's inequality with the exponents \(\bar H/H\) and \(\bar H/H'\) its contribution is at most
\[
 \bigl(\E e^{\bar Ha(\1\{\sigma=1\}-1/q)}\bigr)^{H/\bar H}\bigl(\E e^{(\bar H/H')v(\1\{\sigma=j\}-1/q)}\bigr)^{H'/\bar H}\le\gamma(\bar Ha),
\]
by \eqref{eq:gmon}. So the average over the colours is at most \(F_{\bar H}\), and (a) applies.
\end{proof}

By conditioning on the edges outside \(\Lam_M\), (b) also holds for the measures \(\phi\) (with \(H=0\)) and \(\phi_H\) in the whole plane, for \(f\) supported in \(\Lam_M\).

\begin{lemma}\label{le:compare}
Let \(A_0\ge1\), \(0<H\le1\) and \(M\le A_0L(H)\). There is \(c(A_0)>0\) with \(\phi^\xi_{\Lam_M,H}(X)\ge c(A_0)\,\phi^\xi_{\Lam_M,0}(X)\) for every event \(X\) that depends on lattice edges, and every \(\xi\).
\end{lemma}

\begin{proof}
Sum over the ghost edges. A cluster that \(\xi\) does not wire to \(\fg\) then has the weight \(1-e^{-u}+qe^{-u}\) with \(u=H|\cC|\), instead of \(q\) at zero field. As \(\gamma(u)=\frac1qe^{(1-1/q)u}(1+(q-1)e^{-u})\), the density of the law of the lattice edges under \(\phi^\xi_{\Lam_M,H}\) with respect to \(\phi^\xi_{\Lam_M,0}\) is a constant times \(\prod\gamma(u)e^{-(1-1/q)u}\), that is, a constant times \(F_H\). So it is \(F_H/\E^\xi_{\Lam_M,0}[F_H]\ge\exp(-C(1+A_0)^2)\), by Lemma~\ref{le:moments}(a).
\end{proof}

\begin{lemma}\label{le:lower}
Let \(A_0\ge1\), \(0<H\le1\) and \(L=L(H)\). There is \(c(A_0)>0\) with
\[
 \phi_H[x\con y\not\con\fg]\ge c(A_0)\,\pi(L)^2\qquad\text{if }L\le|x-y|\le A_0L .
\]
\end{lemma}

\begin{proof}
Put \(R=A_0L\), and let \(w\) be a vertex with \(x,y\in\Lam_R(w)\). Constants may depend on \(A_0\). Condition on all edges outside \(\Lam_{4R}(w)\). For \(\lambda>0\) let \(X_\lambda\) be the event that \(x\) and \(y\) are joined in \(\Lam_{2R}(w)\), that there is a dual-open circuit around \(\Lam_{2R}(w)\) in \(\Lam_{3R}(w)\), and that the cluster of \(x\) has at most \(\lambda L^2\pi(L)\) vertices.

Consider first \(H=0\) and any boundary condition on \(\Lam_{4R}(w)\). The dual-open circuit exists with probability at least \(c\). Given the outermost one, the law inside is free on a set that contains \(\Lam_{2R}(w)\). There \(x\) and \(y\) are joined in \(\Lam_{2R}(w)\) with probability at least \(c\pi(L)^2\): both are joined to distance \(L/4\) with probability at least \(c\pi(L)\) by mixing, and a bounded number of circuits and crossings of rectangles joins these arms, by FKG. On the other hand, the expected number of vertices \(z\) in the cluster of \(x\), on the event that \(x\con y\) and that the dual circuit exists, is at most the sum over \(z\in\Lam_{3R}(w)\) of the probability that \(x\), \(y\) and \(z\) are joined in \(\Lam_{3R}(w)\). Let \(k\) be the smaller one of \(|z-x|\) and \(|z-y|\). By mixing for boxes around \(x\), \(y\), \(z\) whose doubles lie in \(\Lam_{4R}(w)\), and \(\pi(k)\pi(k,L)\asymp\pi(L)\), this probability is at most \(C\pi(L)^2\pi(\min(k,L))\). By \eqref{eq:sums} the sum is at most \(CL^2\pi(L)^3\). By Markov's inequality the probability of \(X_\lambda\) is at least \(c\pi(L)^2\) if \(\lambda\) is large enough, depending on \(A_0\).

By Lemma~\ref{le:compare} the same holds, with another \(c\), in the field \(H\). On \(X_\lambda\) the cluster of \(x\) and \(y\) is not wired to anything by the boundary condition. By \eqref{eq:t} it is not joined to \(\fg\) with conditional probability at least \(e^{-H\lambda L^2\pi(L)}\ge e^{-4\lambda}\).
\end{proof}

\section{The mass on the lattice}\label{sec:mass}

\emph{Reflection positivity.} Let \(\Theta_0\) be the reflection \(x_1\mapsto-x_1\), acting on functions of the colours, and let \(\tau\) be the shift by \(1\) in the direction \(e_1=(1,0)\). By (i) of Theorem~\ref{th:lattice}, \(\mu_H\) is the limit of the Potts measures with free boundary conditions in boxes that are symmetric with respect to a given vertical line through vertices or through midpoints of edges. Let \(F\) be a real bounded function of the colours in \(\{x_1\ge0\}\). For the reflection in the line \(x_1=0\), the Markov property gives \(\E[\Theta_0F\cdot F]\ge0\). For the reflection in the line \(x_1=\frac12\), the coupling across the line is \(\beta_c\sum\1\{\sigma_x=\sigma_{x'}\}=\beta_c\sum\sum_i\1\{\sigma_x=i\}\1\{\sigma_{x'}=i\}\), where \(x'\) is the image of \(x\). So the measure is reflection positive for this reflection as well \cite{FILS}. Consequently \(\langle F,F'\rangle=\E[\Theta_0F\cdot F']\) is a nonnegative symmetric form, and \(\tau\) is symmetric for it and bounded by \(1\). The composition of the two reflections is \(\tau\), so \(\langle F,\tau F\rangle\ge0\) by the second reflection. By the spectral theorem, applied to \(F-\E F\), there is a finite measure \(\varrho_F\) on \([0,1]\) with
\begin{equation}\label{eq:RP}
 \Cov_{\mu_H}(\Theta_0F,\tau^kF)=\int_{[0,1]}\lambda^k\,d\varrho_F(\lambda)\qquad(k=0,1,2,\dots).
\end{equation}
In particular this covariance is a log-convex function of \(k\).

\begin{proof}[Proof of Theorem~\ref{th:lattice}(iii)]
The lower bound was shown at the end of Section~\ref{sec:decay}. For the upper bound let \(L=L(H)\),
\[
 F=\sum_{x\in[0,L]^2\cap\Z^2}\1\{\sigma_x=1\}\qquad\text{and}\qquad A(k)=\Cov_{\mu_H}(\Theta_0F,\tau^kF).
\]
First, \(A(0)\le\Var F\le CL^4\pi(L)^2\). If \(H\le\frac12\), use Lemma~\ref{le:moments}(b) in \(\Lam_L\) with \(H'=H\), \(f=\pm H\) on \([0,L]^2\) and \(f=0\) elsewhere. As \(L(2H)\ge cL(H)\), it gives \(\E\,e^{H|F-b|}\le C\) with \(b=(L+1)^2/q\). So \(\Var F\le\E(F-b)^2\le C/H^2\le CL^4\pi(L)^2\), by \eqref{eq:HL}. If \(H>\frac12\), then \(L\le C\) and the bound is trivial. Secondly, \(A(2L)\ge cL^4\pi(L)^2\), by \eqref{eq:cov} and Lemma~\ref{le:lower}, since the vertices in question have distance between \(2L\) and \(4L\). By log-convexity, for \(k\ge2L\),
\[
 A(k)\ge A(2L)\Bigl(\frac{A(2L)}{A(0)}\Bigr)^{\frac k{2L}-1}\ge cL^4\pi(L)^2e^{-Ck/L}.
\]
If the covariances decay with rate \(m\) as in (iii), then \(A(k)\le(L+1)^4C_me^{-mk}\) for all \(k\). Hence \(m\le C/L\).

Now let \(q=3\). By \cite[Theorem~1.4]{PeiNesting} \(\pi(r)=r^{-2/15+o(1)}\). With \eqref{eq:HL} this gives \(H=L(H)^{-28/15+o(1)}\) and \(L(H)=H^{-15/28+o(1)}\).
\end{proof}

\section{The scaling limit}\label{sec:field}

In this section \(q=3\). Let \(\mathrm e(j)=e^{2\pi ij/3}\) and \(\Phi_N=a_N\sum_x\mathrm e(\sigma_x)\delta_{x/N}\). For each colour \(j\)
\begin{equation}\label{eq:colours}
 \Phi_N^{(j)}=\tfrac23\re\bigl(\mathrm e(-j)\Phi_N\bigr),
\end{equation}
so it is enough to consider the complex field \(\Phi_N\). For a field \(\Phi\) we use the notation \(\Phi^{(j)}\) in the same sense. Let \(Q_R=[-R,R]^2\). We start from the following result at zero field.

\begin{proposition}[{\cite[Theorem~1.2]{PeiField}}]\label{pr:zero}
At \(H=0\) the fields \(\Phi_N\) converge in law, in \(H^{-s}_{\rm loc}\) for every \(s>1\), to a field \(\Phi\). Its law is invariant under translations and rotations, and \(\Phi(f(\lambda\,\cdot))\law\lambda^{-28/15}\Phi(f)\) for \(\lambda>0\), jointly for all \(f\in C_c^\infty(\R^2)\).
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{th:field}(a)]
Fix \(h>0\). We have \(\pi\asymp\varpi\), so \(H_NN^2\pi(N)\asymp h\) and by \eqref{eq:pi}
\begin{equation}\label{eq:LN}
 c(h)N\le L(H_N)\le C(h)N\qquad\text{for all large }N,
\end{equation}
where \(c(h)\) and \(C(h)\) can be chosen locally uniformly in \(h>0\). Let \(\mu_N^{h,R}\) be the critical Potts measure in the plane with the field \(H_N\) at the vertices of \(\Lam_{RN}\) only. Its density with respect to \(\mu_0\) is proportional to \(e^{h\Phi_N^{(1)}(1_{Q_R})}\).

\emph{Step 1: fixed \(R\).} Let \(f_\eps\in C_c^\infty(\R^2)\) with \(0\le f_\eps\le1\) be equal to \(1_{Q_R}\) outside the \(\eps\)-neighbourhood \(U_\eps\) of the boundary of \(Q_R\). Since \(\E_{\mu_0}[\mathrm e(\sigma_x)\overline{\mathrm e(\sigma_y)}]=\phi[x\con y]\le C\pi(|x-y|)^2\), \eqref{eq:pi} gives
\[
 \E_{\mu_0}|\Phi_N(1_{Q_R}-f_\eps)|^2\le Ca_N^2\pi(N)^2\sum_{x,y\in NU_\eps}\Bigl(1+\frac N{1+|x-y|}\Bigr) .
\]
The kernel \(1+|z-w|^{-1}\) is locally integrable in the plane and \(a_N\pi(N)\asymp N^{-2}\), so the upper limit of this as \(N\to\infty\) tends to \(0\) as \(\eps\to0\). With Proposition~\ref{pr:zero} it follows that \((\Phi_N,\Phi_N(1_{Q_R}))\) converges in law under \(\mu_0\) to \((\Phi,\Phi(1_{Q_R}))\), where \(\Phi(1_{Q_R})\) is the limit of \(\Phi(f_\eps)\) in \(L^2\). By Lemma~\ref{le:moments}(b) with \(H=0\) and \(H'=\tau a_N\), \(\sup_N\E_{\mu_0}[e^{\tau|\Phi_N^{(1)}(1_{Q_R})|}]<\infty\) for every \(\tau>0\), the supremum over all large \(N\). So the densities are uniformly integrable, and their normalizations \(\E_{\mu_0}[e^{h\Phi_N^{(1)}(1_{Q_R})}]\) are at least \(1\) by Jensen's inequality. Hence under \(\mu_N^{h,R}\) the field \(\Phi_N\) converges in law to \(P^{h,R}\), the law of \(\Phi\) with the density \(e^{h\Phi^{(1)}(1_{Q_R})}/\E[e^{h\Phi^{(1)}(1_{Q_R})}]\).

\emph{Step 2: \(R\to\infty\).} In \(\Lam_{RN}\) the measures \(\mu_N^{h,R}\) and \(\mu_{H_N}\) have the same field \(H_N\). Given the edges outside \(\Lam_{RN}\), both have a random-cluster law \(\phi^\xi_{\Lam_{RN},H_N}\) in \(\Lam_{RN}\). Let \(r<R\). By Propositions~\ref{pr:peierls} and~\ref{pr:tv}, \eqref{eq:LN} and the argument for (i) of Theorem~\ref{th:lattice}, the laws of the colours in \(\Lam_{rN}\) under the two measures differ by at most \(C(h,r)e^{-c(h)(R-r)}\) in total variation, for all large \(N\). So for every bounded continuous function \(G\) of the field in the interior of \(Q_r\), the numbers \(\E_{\mu_{H_N}}[G(\Phi_N)]\) form a Cauchy sequence, and their limit is \(\lim_{R\to\infty}\E_{P^{h,R}}[G]\). The laws of \(\Phi_N\) under \(\mu_{H_N}\) are tight in \(H^{-s}_{\rm loc}\) for the same reason. So they converge to a law \(P^h\), and
\begin{equation}\label{eq:tvfield}
 \bigl\|P^h|_{Q_r}-P^{h,R}|_{Q_r}\bigr\|_{\rm TV}\le C(h,r)e^{-c(h)(R-r)},
\end{equation}
where \(|_{Q_r}\) denotes the restriction to the interior of \(Q_r\). By \eqref{eq:colours} the three colour fields converge jointly.

\emph{Invariance.} Translation invariance follows from that of \(\mu_{H_N}\). For rotations replace \(Q_R\) by the disc \(B_R\) of radius \(R\) in both steps. The bound of Step~2 is of the same form, since \(B_R\) contains \(Q_{R/\sqrt2}\). The law of \(\Phi\) is invariant under rotations about the origin by Proposition~\ref{pr:zero}, hence so is its law with density proportional to \(e^{h\Phi^{(1)}(1_{B_R})}\), and so is the limit \(P^h\).
\end{proof}

We write \(\Phi^h\) for a field with the law \(P^h\). The steps above also work if \(h\) is replaced by a sequence \(h_N\to h\), since all bounds are locally uniform in \(h\).

\begin{proof}[Proof of Theorem~\ref{th:field}(b)]
\emph{Decay.} Let \(G\) and \(G'\) be bounded by \(1\) and measurable with respect to \(\Phi^h\) in the interior of \(Q_r\) and outside \(Q_{r+d}\). Theorem~\ref{th:lattice}(ii) and \eqref{eq:LN} give in the limit
\begin{equation}\label{eq:fieldmix}
 |\Cov(G,G')|\le C(h,r)e^{-c(h)d},
\end{equation}
first for continuous functions and then for all. By Lemma~\ref{le:moments}(b), applied given the edges outside a box, \(\sup_N\E_{\mu_{H_N}}[e^{\tau|\Phi_N^{(j)}(f)|}]<\infty\) for all \(\tau>0\), \(f\in C_c^\infty(\R^2)\) and \(j\), again over large \(N\). So all moments of \(\Phi_N^{(j)}(f)\) converge to those of \(\Phi^{h,(j)}(f)\). Davydov's inequality \cite{Davydov} bounds a covariance by \(12\,\alpha^{1/2}\) times the product of the norms in \(L^4\), where \(\alpha\) is the supremum of \(|\Prob(E\cap E')-\Prob(E)\Prob(E')|\) over the events \(E,E'\) of the two \(\sigma\)-fields. With \eqref{eq:fieldmix} and translation invariance we obtain
\[
 |\Cov(\Phi^{h,(i)}(f),\Phi^{h,(j)}(T_ug))|\le C(f,g,h)\,e^{-c(h)u}\qquad(u\ge0),
\]
with a new \(c(h)>0\) that depends on \(h\) only. So \(m(h)>0\).

\emph{Scaling.} By Proposition~\ref{pr:zero}, \((\Phi(f))_f\law(\lambda^{28/15}\Phi(f(\lambda\,\cdot)))_f\). Under this substitution \(h\Phi^{(1)}(1_{Q_R})\) becomes \(h\lambda^{28/15}\Phi^{(1)}(1_{Q_{R/\lambda}})\). Let \(R\to\infty\) and use \eqref{eq:tvfield}. This gives
\[
 (\Phi^h(f))_f\law\bigl(\lambda^{28/15}\,\Phi^{h\lambda^{28/15}}(f(\lambda\,\cdot))\bigr)_f .
\]
Since \((T_ug)(\lambda\,\cdot)=T_{u/\lambda}(g(\lambda\,\cdot))\), the covariances at \(h\) and distance \(u\) are \(\lambda^{56/15}\) times those at \(h\lambda^{28/15}\) and distance \(u/\lambda\), for the test functions \(f(\lambda\,\cdot)\) and \(g(\lambda\,\cdot)\). So \(m(h)=\lambda^{-1}m(h\lambda^{28/15})\) for all \(\lambda>0\). With \(\lambda=h^{-15/28}\) we get \(m(h)=h^{15/28}m(1)\). By rotation invariance \(m(1)\) does not depend on the unit vector \(e\).

\emph{The mass is finite.} Let \(e=e_1\), and let \(f\in C_c^\infty(\R^2)\) be nonnegative, not identically zero, and supported in \((0,1)\times(-1,1)\). Put \(\tilde f(x_1,x_2)=f(-x_1,x_2)\) and
\[
 G(u)=\Cov\bigl(\Phi^{h,(1)}(\tilde f),\Phi^{h,(1)}(T_uf)\bigr)\qquad(u\ge0).
\]
By \eqref{eq:RP} for \(F=\Phi_N^{(1)}(f)\), the convergence of second moments and the continuity of \(G\), the function \(G\) is log-convex on \([0,\infty)\). Let \(u_0=C(h)+2\) with \(C(h)\) from \eqref{eq:LN}. In the covariance \(\Cov(\Phi_N^{(1)}(\tilde f),\Phi_N^{(1)}(T_{u_0}f))\) all pairs of vertices have distances between \(L(H_N)\) and \(A_0L(H_N)\) for some \(A_0=A_0(h)\). By \eqref{eq:cov}, Lemma~\ref{le:lower} and \eqref{eq:LN} it is at least \(c(h)a_N^2N^4\pi(N)^2\ge c(h)\), with constants that depend also on \(f\). So \(G(u_0)>0\). Suppose that \(m(h)=\infty\). Then for every \(m\) there is \(C_m\) with \(G(v)\le C_me^{-mv}\), and for \(v>u_0\) log-convexity gives
\[
 G(u_0)\le G(0)^{1-u_0/v}\,G(v)^{u_0/v}\le G(0)^{1-u_0/v}\,C_m^{u_0/v}\,e^{-mu_0}.
\]
Let \(v\to\infty\) and then \(m\to\infty\). It follows that \(G(u_0)=0\), a contradiction. So \(\bC=m(1)\in(0,\infty)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:field}(c)]
Let \(N=N(H)\) and \(h_N=H/a_N=HN^2\varpi(N)\). Since \(\varpi\) does not increase, the choice of \(N\) gives \(1\le h_N\le(N/(N-1))^2\). So \(h_N\to1\) as \(H\downarrow0\), and by the remark after the proof of (a) the field \(\Phi_N\) under \(\mu_H\) converges in law to \(\Phi^1\). Let \(Q=[0,1)^2\). The variables \(\Phi_N^{(1)}(1_Q)\) converge in law too. Indeed, Step~1 approximates \(1_Q\) by smooth functions in \(L^2(\mu_0)\), the densities of \(\mu_N^{h_N,R}\) are bounded in \(L^2(\mu_0)\), and by Step~2 the laws under \(\mu_H\) and \(\mu_N^{h_N,R}\) are close for large \(R\). By Lemma~\ref{le:moments}(b) these variables also have uniformly bounded exponential moments. By translation invariance
\[
 \E_{\mu_H}\bigl[\Phi_N^{(1)}(1_Q)\bigr]=a_NN^2\bigl(\mu_H(\sigma_0=1)-\tfrac13\bigr)=\frac{\mu_H(\sigma_0=1)-\frac13}{\varpi(N)} .
\]
The left side converges to \(B=\E[\Phi^{1,(1)}(1_Q)]<\infty\). Moreover \(\mu_H(\sigma_0=1)-\frac13=\frac23\phi_H[0\con\fg]\ge c\pi(L(H))\) by \cite[Theorem~1.10]{DM}, and \(\pi(L(H))\asymp\varpi(N(H))\) by \eqref{eq:pi}. So \(B>0\).
\end{proof}

With \(\varpi(N)=N^{-2/15+o(1)}\) and \(N(H)=H^{-15/28+o(1)}\) the magnetization is \(H^{1/14+o(1)}\).

\begin{remark}
The two masses are related by \(\limsup_{H\downarrow0}m(H)N(H)\le\bC\). To see this, let \(F\) and \(F'\) be linear combinations of the indicators \(\1\{\sigma_x=i\}\) with \(x_1\ge0\). By the definition of \(m(H)\) the measures in \eqref{eq:RP} for \(F\) and \(F'\) are supported in \([0,e^{-m(H)}]\), so by the Cauchy--Schwarz inequality \(|\Cov(\Theta_0F,\tau^kF')|\le(\Var F\,\Var F')^{1/2}e^{-m(H)k}\). Every pair of test functions can be brought into this position by translations, and the bound passes to the limit \(N=N(H)\to\infty\). We do not know whether \(m(H)N(H)\) converges to \(\bC\).
\end{remark}

\section{What remains open}\label{sec:open}

\emph{Negative field.} Let \(q=3\) and \(H<0\), so that the first colour is suppressed. Our proof fails at its first step. The factor \(e^H-1\) is negative, and there is no random-cluster measure in which clusters joined to the ghost have the first colour. One can instead regard \(-H>0\) as a field on the other two colours. Then a large cluster has one of these two colours, but the field does not decide which one. A circuit of large clusters no longer separates the inside from the outside, and the symmetry between the two colours remains. One expects a different behaviour. As \(H\to-\infty\) the first colour disappears, and the model becomes an Ising model whose critical temperature is higher than that of the three-state model. According to the numerical work of Lepori, T\'oth and Delfino \cite{LTD}, for small \(H<0\) the transition of this Ising type also lies above the critical temperature of the three-state model. In \cite{DG} it had been placed exactly there. So at our temperature the two remaining colours should be ordered. The covariances in the symmetric state would then not decay, while there should be a mass in each of the two ordered states. We know no proof of any of this.

\emph{The spectrum.} For the Ising model the lowest mass is isolated in the spectrum of the limiting field \cite{JKgap}. For \(q=3\) we only know that the spectrum has a gap above the vacuum. We know neither whether \(m(h)\) belongs to a single particle nor any mass ratio.

\emph{Other values of \(q\).} The chain of clusters exists for all real \(1\le q<4\) \cite[Theorem~7.5]{DMT}. For \(q=4\) this theorem and the crossing estimate in general quads are expected to fail \cite{DMT}, and we do not know what could replace the chain.

\emph{Constants.} We expect that \(m(H)N(H)\to\bC\) as \(H\downarrow0\). The remark above gives one inequality.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, run numerical checks of some of the identities and inequalities, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}